\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{xcolor}
\usepackage[para]{footmisc}
\usepackage{ragged2e}

\usepackage{booktabs,array}
\usepackage{hyperref}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\H@@footnotetext}{\dimexpr\wd\FN@tempboxa *}{\dimexpr(\wd\FN@tempboxa+4em) *}{}{\PackageWarning{article}{footmisc patch failed}}
\makeatother
\usepackage{tikz}
\usepackage{tikz-cd}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black}

\definecolor{penHua}{RGB}{31,84,160}
\newcommand{\brkus}{\textunderscore\allowbreak}
\newcommand{\leancommit}{fff62eee006f3db4643eff39040f4c22834e2ae7}
\newcommand{\repo}{https://github.com/Commutator-IO/FunctionalDependency}
\newcommand{\LL}[3]{\href{\repo/blob/\leancommit/FunctionalDependency/#1.lean\#L#2}{\texttt{\let\_\brkus#3}}}
\newcommand{\poolcommit}{091ca8721dc31a5f823b5b33af8b6d26095d67ea}
\newcommand{\LP}[3]{\href{https://github.com/LeanPool/lean-pool/blob/\poolcommit/LeanPool/RelationalDependencies/#1.lean\#L#2}{\texttt{\let\_\brkus#3}}}
\newcommand{\excommit}{df68cfe9c043d1f73ddc3b7d13c9534698a5f062}
\newcommand{\BA}[2]{\LL{Basic}{#1}{#2}}
\newcommand{\SB}[2]{\LL{SBOM/Basic}{#1}{#2}}
\newcommand{\RQ}[2]{\LL{SBOM/Requests}{#1}{#2}}
\newcommand{\VX}[2]{\LL{SBOM/Vex}{#1}{#2}}
\newcommand{\VB}[2]{\LL{SBOM/VexBridge}{#1}{#2}}
\newcommand{\RD}[2]{\LL{SBOM/RealDocs}{#1}{#2}}
\newcommand{\TP}[2]{\LL{SBOM/ToolPair}{#1}{#2}}
\newcommand{\NR}[2]{\LL{SBOM/Nginx2Root}{#1}{#2}}
\newcommand{\EB}[2]{\LL{Eurocode/Basic}{#1}{#2}}
\newcommand{\ES}[2]{\LL{Eurocode/Steel}{#1}{#2}}
\newcommand{\EP}[2]{\LL{Eurocode/PortalFrame}{#1}{#2}}
\newcommand{\RI}[2]{\LL{Eurocode/RealIfc}{#1}{#2}}
\newcommand{\AK}[2]{\LL{Process/Alkylation}{#1}{#2}}
\newcommand{\AR}[2]{\LP{Armstrong}{#1}{#2}}
\newcommand{\CL}[2]{\LP{Closure}{#1}{#2}}
\newcommand{\BC}[2]{\LP{BoyceCodd}{#1}{#2}}
\newcommand{\FC}[2]{\LP{FastCheck}{#1}{#2}}
\newcommand{\AP}[2]{\LP{Approximate}{#1}{#2}}
\newcommand{\PB}[2]{\LP{Basic}{#1}{#2}}
\newcommand{\UP}[2]{\LL{Update}{#1}{#2}}
\newcommand{\FT}[2]{\LL{Eurocode/FlatTable}{#1}{#2}}
\newcommand{\MV}[2]{\LP{Multivalued}{#1}{#2}}
\newcommand{\EX}[2]{\href{\repo/blob/\excommit/FunctionalDependency/Examples.lean\#L#1}{\texttt{\let\_\brkus#2}}}
\newcommand{\doi}[1]{doi:\href{https://doi.org/#1}{#1}}

\title{Converting a bill of materials without loss:\\three engineering fields, checked in Lean}
\author{Michel Hua}
\date{December 2026}

\begin{document}
\sloppy
\raggedbottom\setlength{\skip\footins}{9pt plus 3pt minus 3pt}
\maketitle

\begin{abstract}
A steel frame, a refinery stream and a software product each have a bill of materials, and in each
field it is kept in several forms. A building model writes the yield strength on every beam, while
an analysis program keeps it once in a table of steel grades; a stream can be listed by component
or by molecular formula; a software bill is written in SPDX or in CycloneDX. When can one form be
converted into the other without losing or inventing anything? We give one condition for the three
fields: two lines with the same key must carry the same values. Databases call it a functional
dependency. We prove in the Lean~4 proof assistant that it is necessary and sufficient for every
table, then read it in each field. For steel, the Eurocode cross-section checks give the same verdict
on both sides. For the stream, the formula carries the material balance but not the difference between
two isomers. For software, the package URL works as a key inside one tool's files and fails between
two tools. A short script, \texttt{fdcheck}, runs the check on real files, here on 50 public IFC
files and the bills of 20 container images. An appendix contains the classical theory behind the
condition, also proved in Lean, up to the completeness theorem of Beeri, Fagin and Howard.
\end{abstract}


\section{Introduction}
\label{sec:intro}

A bill of materials lists the parts of something, with a few attributes for each. The same bill
often exists in two forms, because two tools need it, and somebody has to convert one into the other.
This article looks at three such conversions.

\begin{itemize}
\item \emph{Steel.} A building model lists beams and columns, and writes on each its profile, IPE~300,
  its steel grade, S355, and the numbers that go with them. A structural analysis program writes the
  area of IPE~300 once, in a table of sections, and the yield strength of S355 once, in a table of
  materials.
\item \emph{Refining.} A stream lists its components. It can be kept by component, isobutane and
  n-butane on two lines, or merged by molecular formula, $\mathrm{C_4H_{10}}$ on one.
\item \emph{Software.} A container image lists its packages, in one of two formats, SPDX or CycloneDX.
\end{itemize}

The same thing can go wrong in all three. Suppose that one S355 beam says 355~MPa and another
345~MPa. There is no material table to build, since the line for S355 would need two values. A converter
then has to pick one, and the analysis runs on numbers that are not those of the model. In the same way,
a table with one line for $\mathrm{C_4H_{10}}$ cannot say whether the molecule reacts, because isobutane
does and n-butane does not. The condition that rules this out fits in a sentence:
\emph{two lines with the same key have the same values}. It is a functional dependency, written
$\textit{grade}\to\textit{yield strength}$, and it comes from the theory of relational databases, where
it decides how a table may be split into smaller ones~\cite{codd1970,heath1971}.

Table~\ref{tab:summary} gives the key of each bill, what the key has to determine, and what we found to
fail.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
Setting & Key & Attributes it determines & What breaks\\
\midrule
Steel members, BIM $\to$ analysis (Section~\ref{sec:eurocode}) & grade; profile & $f_y$, $E$; area $A$ &
Two members of one grade with different $f_y$: no material table. Non-structural members have no
bar. In a real IFC file: no yield strength at all, and a profile with two dimensions missing.\\
\addlinespace
Refinery stream (Section~\ref{sec:process}) & molecular formula & molar mass & Isobutane and
n-butane share $\mathrm{C_4H_{10}}$: no table keyed by formula can say which one reacts, and
lumping the kinetics by formula is not exact.\\
\addlinespace
Software bills, SPDX $\leftrightarrow$ CycloneDX (Section~\ref{sec:data}) & package URL & name,
version, supplier & Services are lost from CycloneDX to SPDX. Between two tools the package URL
is not a shared key (32 of 149 agree). VEX states merge in
translation (Appendix~\ref{app:vex}).\\
\addlinespace
Public files (Section~\ref{sec:tool}) & profile name & section & Fails once in 25 IFC files with
bars (\texttt{30mm\_Square}); 14 of them give some bars no profile, 24 no strength.\\
\bottomrule
\end{tabular}
\caption{The three applications and the corpus: the key, what it must determine, and what fails.}
\label{tab:summary}
\end{table}

Section~\ref{sec:fd} states the condition and proves that it is exactly the right one, with tables as the
only prerequisite. Sections~\ref{sec:eurocode}, \ref{sec:process} and~\ref{sec:data} take the three bills
in turn, each with its key, its failures and the files we tried. Section~\ref{sec:tool} runs the check on public files.
Appendix~\ref{app:theory} goes further into the theory, for readers who want to handle several
dependencies at once; the three sections on the bills do not need it.

\emph{What is new, and what is not.} The theorems on functional dependencies are classical, dating from
1971 to 1995, and some were machine-checked long before this article (Section~\ref{sec:discussion}). The
contribution is the use made of them: one condition that decides whether a conversion is possible in
three engineering fields, the assumptions of each encoding written out and proved or refuted, and the
check run on public files. The appendix adds a Lean proof of the completeness theorem of Beeri, Fagin and
Howard, of which we found no earlier formalisation.

The theorems, and every statement that carries a footnote to the code, are proved in Lean~4~\cite{lean4}
with Mathlib~\cite{mathlib}. The general theory of dependencies, first written in this repository, is now
in lean-pool, project \texttt{RelationalDependencies}~\cite{leanpoolrd}, which the repository imports;
the applications and the examples stay in the repository. The footnote links to the proof at a fixed
commit, of lean-pool for the general theory and of the repository otherwise. The
results on the corpus of Section~\ref{sec:tool} come from a script and are not proved. A proof checked by Lean
holds for every input that meets its hypotheses, not only for the files that were tried.

\section{When a column can have its own table}
\label{sec:fd}

\subsection{Tables and dependencies}

Think of a table as a set of rows, each row having a value in each column. A column is then a
function from rows to values: $\textit{grade}(r)$ is the grade of row~$r$.

\begin{definition}
Let $X$ and $Y$ be two columns of a table with rows $R$. The \emph{functional dependency}
$X\to Y$\footnote{\PB{36}{Holds}.} holds when any two rows with the same value of $X$ have the same value of $Y$:
\[\forall r,s\in R,\qquad X(r)=X(s)\ \Longrightarrow\ Y(r)=Y(s).\]
\end{definition}

Equivalently, $Y$ is a function of $X$: there is a map $f$ with $Y(r)=f(X(r))$ for every
row.\footnote{\PB{43}{holds\_iff\_exists\_comp}; Mathlib calls this
\texttt{Function.FactorsThrough}.}
A column with no repeated value, such as an identifier, determines every other
column.\footnote{\PB{49}{holds\_of\_injective}.} $X$ and $Y$ may be several columns at once: the pair
(profile, grade) is one column whose values are pairs.

\begin{example}\label{ex:parts}
In the table
\begin{center}
\begin{tabular}{llll}
\toprule
part & material & density (kg/m$^3$) & mass (kg)\\
\midrule
bolt M12 & S355 & 7850 & 0.11\\
plate 10 & S355 & 7850 & 39.3\\
bracket & AlMg3 & 2660 & 0.82\\
\bottomrule
\end{tabular}
\end{center}
material~$\to$~density holds: both S355 rows say 7850. Change the second 7850 into 7800 and it
fails. Material~$\to$~mass fails: two parts of the same material weigh differently, and nobody
expects otherwise.
\end{example}

\subsection{Moving a column to its own table}

Normalising Example~\ref{ex:parts} means writing the density once per material: a table
$\textit{materials}(\textit{name},\textit{density})$ and, in the parts table, a reference to a
row of it. Three requirements make this a faithful copy: the names in the material table are
distinct, so that a name finds one row; every material row is used by some part, so that the table
invents nothing; and following a part's reference gives back its material name and its density.

\begin{theorem}\label{th:norm}
Let $X$ and $Y$ be columns of a table with rows $R$.\footnote{\PB{54}{exists\_normalization\_iff\_holds}.} There are a set $M$ (the rows of the new
table), a reference $\kappa\colon R\to M$ from each row to a row of $M$, and two columns
$d\colon M\to\operatorname{values}(X)$ and $v\colon M\to\operatorname{values}(Y)$ such that
\begin{itemize}
\item $d$ is injective (distinct names) and $\kappa$ is surjective (every row of $M$ is used),
\item $d(\kappa(r))=X(r)$ and $v(\kappa(r))=Y(r)$ for every row $r$,
\end{itemize}
if and only if the functional dependency $X\to Y$ holds.
\end{theorem}

\begin{proof}
If such a table exists and $X(r)=X(s)$, then $d(\kappa(r))=d(\kappa(s))$, so $\kappa(r)=\kappa(s)$
because $d$ is injective, and $Y(r)=v(\kappa(r))=v(\kappa(s))=Y(s)$. Conversely, if $X\to Y$
holds, take for $M$ the set of values of $X$ that occur, for $\kappa(r)$ the value $X(r)$, for
$d$ the inclusion, and for $v(x)$ the value of $Y$ on any row whose $X$ is $x$; the dependency
says that the choice of the row does not matter.
\end{proof}

The proof shows where each requirement is used. Without distinct names, two rows of $M$ may carry
the same name and different densities, and the dependency fails in the joined table. Without every
row used, a material that no part uses has nowhere to go in the flat table, and is lost when the
tables are joined back. The new table is moreover unique: any two choices of $M$ are in bijection,
compatibly with the names.\footnote{\PB{70}{exists\_equiv\_range}.}

\subsection{Splitting a table in two: Heath's theorem}

Databases phrase the same question with joins. Take a table $T$ with three columns $A$, $B$, $C$,
seen as a set of triples. Its projection on $A,B$ is the set of pairs $(a,b)$ that occur in some
row, and likewise on $A,C$. The \emph{join} of the two projections is the set of triples $(a,b,c)$
such that $(a,b)$ occurs in the first and $(a,c)$ in the second. Every row of $T$ is in the
join;\footnote{\BA{143}{subset\_join\_proj}.} the question is whether the join adds rows that were not there.

\begin{theorem}[Heath~\cite{heath1971}]\label{th:heath}
If $A\to B$ holds in $T$,\footnote{\BA{148}{join\_proj\_eq\_of\_fd}.} then $T$ is the join of its projections on $A,B$ and on $A,C$.
\end{theorem}

\begin{proof}
Let $(a,b,c)$ be in the join: some row $(a,b,c')$ gives the pair $(a,b)$ and some row $(a,b',c)$
gives the pair $(a,c)$. Both rows have $A=a$, so $b=b'$ by the dependency, and $(a,b,c)=(a,b',c)$
is a row of $T$.
\end{proof}

Without the dependency the join can add rows: from $\{(0,0,0),(0,1,1)\}$ it produces $(0,0,1)$,
which was not there.\footnote{\BA{156}{exists\_join\_proj\_ne}.} \subsection{From the theorem to a check}

Theorem~\ref{th:norm} turns a conversion into a check. Before building a section table from beams, check
profile~$\to$~area; before building a component table from a software bill, check that the package URL
determines name and version. If the check passes, the separate table exists and is unique, and
joining it back gives the original data. If it fails, no table with that key can hold the data, whatever
the converter does, and the offending rows show what has to be fixed in the source.

Whether $X\to Y$ holds in a finite table is decidable. The definition gives a
quadratic test, comparing every pair of rows, which Lean runs and proves
correct:\footnote{\PB{86}{check}, \PB{89}{check\_iff}.} on the rows $(355,7850)$, $(355,7850)$, $(235,7850)$ it
answers true, and on $(355,7850)$, $(355,7800)$ false. In practice one groups the rows by $X$, with
a sort or a hash map, and looks for a group with two values of $Y$; that takes $O(n\log n)$ or
expected $O(n)$ time and is what the script of Section~\ref{sec:tool} does. Lean also proves that
sorting the rows and comparing neighbours only gives the same answer as comparing every
pair;\footnote{\FC{81}{checkFast\_eq\_check}.} the running times are not formalised. The offending groups
are exactly the rows a user has to correct.

\section{A steel portal frame: BIM and structural analysis}
\label{sec:eurocode}

\paragraph{The bill.} A building
information model, exchanged as IFC~\cite{ifc}, holds physical members, each carrying a profile
name, a steel grade name, a flag saying whether it is structural, and the section and material
properties written on the member. It is a bill of materials with one line per member. A structural analysis program holds bars pointing to a section
table and a material table.

\paragraph{The key.} There are two keys, and two
functional dependencies to check: the grade determines the yield strength $f_y$ and the
elastic modulus $E$, and the profile determines the cross-section area $A$
(Figure~\ref{fig:bim}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw,rounded corners,align=left,inner sep=5pt},
  tab/.style={draw,align=left,inner sep=4pt,fill=black!3}]
\node[box] (bim) at (0,0) {\textbf{BIM view} (IFC)\\[2pt]
  \begin{tabular}{@{}lllll@{}}
  member & profile & grade & $A$ & struct.\\\hline
  left column & IPE 300 & S355 & 5381 & yes\\
  right column & IPE 300 & S355 & 5381 & yes\\
  beam & IPE 300 & S355 & 5381 & yes\\
  cladding & panel & -- & -- & \textbf{no}
  \end{tabular}};
\node[box] (bars) at (-3,-3.0) {\textbf{analytical view}\\bars: left column,\\right column, beam};
\node[tab,anchor=west] (sec) at (0.6,-2.4) {\textbf{sections}\quad IPE 300: $A=5381$ mm$^2$};
\node[tab,anchor=west] (mat) at (0.6,-3.6) {\textbf{materials}\quad S355: $f_y=355$, $E=210000$ N/mm$^2$};
\draw[->] (bars.east) -- (sec.west);
\draw[->] (bars.east) -- (mat.west);
\draw[->,thick,penHua] (bars.north) -- node[right]{flatten} (bars.north |- bim.south);
\end{tikzpicture}
\caption{The two views of the portal frame. Flattening writes the table values on each bar; the
two functional dependencies (grade $\to f_y,E$; profile $\to A$) restore the tables from the
members. The cladding panel has no bar.}
\label{fig:bim}
\end{figure}

Flattening an analytical model gives a BIM model satisfying both dependencies.\footnote{\EB{111}{AnalyticalModel.gradeFD\_flatten}, \EB{116}{AnalyticalModel.profileFD\_flatten}.}
Conversely the member properties come from a section table and a material table, keyed
injectively by name with every entry used, exactly when the grade name determines $f_y$ and $E$
and the profile name determines $A$:\footnote{\EB{122}{BimModel.exists\_tables\_iff}.} this is
Theorem~\ref{th:norm}, applied twice. 
\paragraph{What breaks.} Two members of one grade with different $f_y$ leave no material table, as in the
introduction. Members flagged non-structural, a partition wall or a
fa\c{c}ade panel, have no analytical counterpart, so the structural members do not cover the BIM
model.\footnote{\EB{136}{BimModel.not\_surjective\_structural}.} A conversion to analysis drops the
cladding, and an honest converter reports it.

\paragraph{What passes: the Eurocode checks.} On the analytical side the verification format of the Eurocodes is a statement about the
attributes: the design value of an action effect does not exceed the design resistance,
$E_d\le R_d$.\footnote{EN~1990, \S6.4~\cite{en1990}; \ES{44}{UlsHolds}.} For a steel member in tension the
design plastic resistance of the gross section is $N_{t,Rd}=Af_y/\gamma_{M0}$,\footnote{EN~1993-1-1,
\S6.2.3~\cite{en1993}; \ES{55}{TensionCheck}.} and for compression of a cross-section of class 1
to 3 the expression is the same.\footnote{\S6.2.4; \ES{52}{compressionResistance}.} The partial factor
$\gamma_{M0}$ is a parameter, since national annexes may set it. Flattening does not change the check: for a bar and for the same member in the flattened model it is the same
statement,\footnote{\ES{93}{bimTensionCheck\_flatten}.} and under the two dependencies the check of a
member depends only on its profile and grade names.\footnote{\ES{99}{BimModel.bimTensionCheck\_congr}.}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\def\W{6}\def\H{4}
\fill[black!6] (\W,0.3) rectangle (\W+0.35,\H-0.3);
\draw[black!45,dashed] (\W,0.3) rectangle (\W+0.35,\H-0.3);
\node[black!55,align=left,anchor=west] at (\W+0.45,1.0) {cladding\\(non-structural)};
\draw[line width=2.2pt] (0,0) -- (0,\H) -- (\W,\H) -- (\W,0);
\foreach \x in {0,\W} {
  \draw (\x-0.35,-0.3) -- (\x,0) -- (\x+0.35,-0.3) -- cycle;
  \draw (\x-0.5,-0.3) -- (\x+0.5,-0.3);
  \foreach \t in {-0.45,-0.25,...,0.45} \draw (\x+\t,-0.3) -- (\x+\t-0.12,-0.45);
}
\draw[->,very thick,red!70!black] (0,\H+1.2) -- (0,\H+0.08)
  node[pos=0,above]{$N_{Ed}=1200$ kN};
\draw[<-,thick,blue!60!black] (-0.9,\H) -- (-0.1,\H);
\draw[<-,thick,blue!60!black] (\W+0.9,\H) -- (\W+0.1,\H)
  node[pos=0,right]{$1500$ kN};
\node[left] at (0,\H/2) {left column};
\node[left] at (\W-0.05,\H/2) {right column};
\node[below] at (\W/2,\H) {beam};
\draw[<->] (0,-0.9) -- node[below]{span} (\W,-0.9);
\begin{scope}[shift={(\W+4.4,\H/2+0.4)},scale=0.55]
  \fill[black!70] (-1,1.5) rectangle (1,1.25);
  \fill[black!70] (-1,-1.5) rectangle (1,-1.25);
  \fill[black!70] (-0.08,-1.25) rectangle (0.08,1.25);
  \node[align=center,font=\footnotesize] at (0,-2.6) {IPE 300, S355\\$A=5381$ mm$^2$};
\end{scope}
\end{tikzpicture}
\caption{The portal frame: two columns and a beam in IPE~300, S355,
and a cladding panel. The loads are illustrative design values for cross-section checks, not the
result of an analysis of the frame.}
\label{fig:portal}
\end{figure}

The portal frame of Figure~\ref{fig:portal} puts the two views side by side with nominal data
cited by name: the area of an IPE~300 from public section catalogues, $f_y=355$~N/mm$^2$ for
S355 up to 40~mm (EN~10025-2~\cite{en10025}) and $E=210000$~N/mm$^2$ (EN~1993-1-1, \S3.2.6). In
the BIM view the cladding is a member like the others, flagged non-structural;\footnote{\EP{79}{portalBim}.} in the analytical view only the three bars exist.\footnote{\EP{92}{portalAnalytical}.} The dependencies hold, so the BIM properties come from tables;\footnote{\EP{121}{portalBim\_exists\_tables}.} the structural members are the bars, with the same
properties;\footnote{\EP{136}{portalAnalytical\_flatten\_eq}.} the cladding is what the conversion drops.\footnote{\EP{157}{portalBim\_not\_surjective\_structural}.}

With $\gamma_{M0}=1.0$ the cross-section resists
$N_{c,Rd}=Af_y=5381\times355\ \mathrm{N}\approx1910$~kN. A column therefore passes the
compression check under 1200~kN\footnote{\EP{170}{column\_compression\_passes}.} and fails it under
2000~kN;\footnote{\EP{178}{column\_compression\_fails}.} the beam passes a tension check under 1500~kN.\footnote{\EP{194}{beam\_tension\_passes}.} Each check carries over to the BIM member.\footnote{\EP{186}{column\_compression\_passes\_bim}, \EP{200}{beam\_tension\_passes\_bim}.} These are
cross-section checks only. A real column of this frame would be governed by flexural buckling
(EN~1993-1-1, \S6.3), and the beam of a portal frame by bending; neither is modelled, and the loads
are not derived from the frame's geometry. The example shows how a check moves from one view to
the other, not that the frame is safe.

\emph{Relation to practice.} In current tools the condition usually holds by construction.
IFC attaches materials and profiles to members through relationships to shared definitions, and
analysis programs reference a library of grades and sections instead of copying $f_y$ or $A$ onto
each bar, so two members of the same grade cannot disagree. Rule-based model checking, studied
since Eastman et al.~\cite{eastman2009} and classified by Solihin and Eastman~\cite{solihin2015},
can test such consistency rules on a given model; it has been applied to structural design codes in
a BIM environment~\cite{goh2024}, and the concepts of EN~1990 and EN~1991 have been encoded as an
ontology for design checking~\cite{jedrzejewska2026}. Such a tool tests one model at a
time. The proof covers them all: whenever the rule passes, the Eurocode check gives the same
verdict on the BIM model and on the analysis model. This is of use where attributes are copied onto
members, as in a model exported and then edited by hand, or exchanged between tools that do not
share a library.

\paragraph{On a real file.} The same check runs on an actual export. We took the example
model that Dlubal Software publishes, under the MIT licence, with the client library of its
structural analysis program RFEM~6~\cite{dlubal}: an IFC4 file with 39 bars and one surface. A
short script copies its materials, profiles and bars into the proofs, pinned by the file's
SHA-256, so that every statement below is proved on that data.\footnote{The script is
\texttt{scripts/ifc\_to\_lean.py}; the data are in \texttt{Eurocode/Data/RfemDemo.lean}.} Each profile name determines the cross-section area, and each material name the Young
modulus, so the section and material tables of the analysis model exist.\footnote{\RI{159}{profileFD\_data},
\RI{165}{gradeFD\_data}, \RI{262}{bim\_exists\_tables}.} The file has 18 bars in steel S235 and
24 bars described as columns.\footnote{\RI{126}{count\_steel}, \RI{120}{count\_columns}.} A design check would
stumble on two gaps. No material carries a yield strength, so $f_y$ has
to be read from the grade name, as in the portal frame.\footnote{\RI{218}{no\_yield\_strength}.}
One profile, the channel \texttt{UU 150/75/125/8/6/12/0/0}, has its flange width and flange
thickness written as \texttt{nan}, not a number; the aluminium beam, bar~39, uses
it.\footnote{\RI{190}{incomplete\_profiles}, \RI{198}{bars\_with\_incomplete\_profile}.} An
analysis program reading this file has no section for that bar. The file is a demonstration
model, not a building, and the script that reads it is outside the proof.

\section{A refinery stream}
\label{sec:process}

\paragraph{The bill.} In process engineering a stream is a bill of materials whose lines are components with
their fractions. Alkylation units of oil refineries combine isobutane with butenes into a
branched octane for gasoline; with 1-butene and isooctane the reaction is
\[
  \mathrm{i\text{-}C_4H_{10}} + \mathrm{C_4H_8} \longrightarrow \mathrm{C_8H_{18}},
\]
and the feed also carries n-butane, which does not react. In the process of Prescott and
Lewis~\cite{texaco1980} the reactor effluent goes to a deisobutanizer whose overhead isobutane
returns to the reactor, then to a debutanizer whose overhead n-butane leaves the unit and whose
bottoms are the alkylate (Figure~\ref{fig:unit}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,
  u/.style={draw=penHua,rounded corners,inner sep=4pt,fill=white,align=center,minimum height=1cm},
  s/.style={->,penHua,thick}]
\node[align=center] (feed) at (0,0) {feed\\i-C$_4$H$_{10}$, n-C$_4$H$_{10}$, C$_4$H$_8$};
\node[u] (r) at (3.6,0) {reactor\\(acid)};
\node[u] (dib) at (6.9,0) {deiso-\\butanizer};
\node[u] (db) at (10.2,0) {debutanizer};
\node (nb) at (10.2,1.6) {n-C$_4$H$_{10}$ out};
\node (alk) at (12.9,0) {alkylate};
\draw[s] (feed) -- (r);
\draw[s] (r) -- (dib);
\draw[s] (dib) -- node[above] {bottoms} (db);
\draw[s] (db) -- (nb);
\draw[s] (db) -- (alk);
\draw[s] (dib.north) -- ++(0,0.8) -| node[pos=0.25,above] {i-C$_4$H$_{10}$ recycle} (r.north);
\end{tikzpicture}
\caption{The stages of an alkylation unit, after~\cite{texaco1980}. Only the reactor changes the
composition; the deisobutanizer separates the two butanes, which share the formula
$\mathrm{C_4H_{10}}$.}
\label{fig:unit}
\end{figure}

\paragraph{What passes: the balances.} The reaction balances carbon and hydrogen,\footnote{\AK{95}{alkylation\_balanced}.}
and an element balance gives the mass balance for any atomic masses, by exchanging the sums of
$\sum_s \nu_s \sum_e n_{s,e}\, m_e$.\footnote{\AK{100}{mass\_balanced\_of\_balanced}, \AK{123}{alkylation\_mass\_balanced}.}
Only the reactor changes the composition, so the balance of the unit is the sum of those of its
stages and the recycle cancels.\footnote{\AK{242}{flowsheet\_balanced}, \AK{268}{alkylation\_unit\_balanced}.}

\paragraph{The key.} The criterion is Theorem~\ref{th:norm} again, with the formula as the
key. The molar mass depends on the formula alone, so it has a table keyed by
formula.\footnote{\AK{136}{exists\_formulaTable\_molarMass}.}

\paragraph{What breaks.} Isobutane and n-butane are both
$\mathrm{C_4H_{10}}$,\footnote{\AK{132}{formula\_not\_injective}.} so no attribute that tells them
apart has a table keyed by formula: neither the tertiary carbon where the reaction takes place nor the stream the
deisobutanizer sends them to\footnote{\AK{145}{not\_exists\_formulaTable\_tertiary}, \AK{277}{not\_exists\_formulaTable\_of\_ne}.}
(Figure~\ref{fig:alkylation}). A bill merged by formula keeps the balance and cannot feed the
unit. Simulators avoid this by construction: in CAPE-OPEN a compound has an identifier of its
own, of which formula and CAS number are properties~\cite[\S7.5.2]{capeopen}. The loss returns
where species are lumped, as petroleum fractions are into pseudo-components defined mainly by a
boiling point~\cite[p.~453]{plazas2012}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,
  t/.style={draw=penHua,rounded corners,inner sep=3pt,fill=white,text=black}]
\node[t] (bom) at (-0.6,0) {\begin{tabular}{@{}lll@{}}
\multicolumn{3}{@{}l}{\textbf{feed}}\\
component & formula & role\\\hline
isobutane & C$_4$H$_{10}$ & reactant\\
n-butane & C$_4$H$_{10}$ & inert\\
1-butene & C$_4$H$_8$ & reactant
\end{tabular}};
\node[t] (byc) at (7.6,1.3) {\begin{tabular}{@{}llll@{}}
\multicolumn{4}{@{}l}{\textbf{keyed by component}}\\
component & formula & $M$ & tertiary C\\\hline
isobutane & C$_4$H$_{10}$ & 58.12 & yes\\
n-butane & C$_4$H$_{10}$ & 58.12 & no\\
1-butene & C$_4$H$_8$ & 56.11 & no
\end{tabular}};
\node[t] (byf) at (7.6,-1.5) {\begin{tabular}{@{}lll@{}}
\multicolumn{3}{@{}l}{\textbf{keyed by formula}}\\
formula & $M$ & tertiary C\\\hline
C$_4$H$_{10}$ & 58.12 & \textcolor{red}{yes \emph{and} no}\\
C$_4$H$_8$ & 56.11 & no
\end{tabular}};
\draw[->,penHua] ([yshift=4pt]bom.east) -- node[above,sloped,pos=0.45,text=black] {every attribute} (byc.west);
\draw[->,penHua] ([yshift=-4pt]bom.east) -- node[below,sloped,pos=0.45,text=black] {$M$ only} (byf.west);
\end{tikzpicture}
\caption{The alkylation feed normalised in two ways. Keyed by component, every attribute has a
table. Keyed by formula, the molar mass $M$ (g/mol) still does, since it depends on the formula
alone; the tertiary carbon does not, because the two butanes share
$\mathrm{C_4H_{10}}$.}
\label{fig:alkylation}
\end{figure}

\paragraph{What breaks in the kinetics.} In the reactor the concentrations follow $c' = \nu\, r(c)$, with
$r = k\,[\mathrm{i\text{-}C_4H_{10}}][\mathrm{C_4H_8}]$ by mass action. Lumping
species into groups gives an exact model of the groups, the exactly lumpable systems of Wei and
Kuo~\cite{weikuo1969}, exactly when two states with the same groups have the same group velocity:
the functional dependency on a vector field.\footnote{\AK{196}{exists\_lumped\_iff}; for a linear
lumping, solutions map to solutions, \AK{206}{hasDerivAt\_lumped}.} Lumping by formula fails it:
a feed of isobutane and butene reacts, the same feed with n-butane instead does not, and both
have the same groups.\footnote{\AK{223}{not\_exists\_lumped\_byFormula}.} Appendix~\ref{app:linear} gives the
linear case.

\paragraph{On a file.} The feed of Figure~\ref{fig:alkylation} is in the repository as a CSV table. We made it up
from the textbook reaction; we had no plant record to test. The script of Section~\ref{sec:tool} finds that its balance passes and that the
formula does not determine the component.

\section{Software bills of materials}
\label{sec:data}

\paragraph{The bill.} The EU Cyber Resilience Act requires a software bill of materials in a machine-readable
format covering at least top-level dependencies (Annex~I, Part~II, point~1~\cite{cra2024}). Two
formats are in use, SPDX~\cite{spdx} and CycloneDX~\cite{cyclonedx}, and they form another pair of
views of the same object. Both are modelled with a few fields each: SPDX packages with
name, version, supplier, package URL and dependencies,\footnote{\SB{45}{SpdxDoc}.} CycloneDX components with
the same fields plus services.\footnote{\SB{60}{CdxDoc}.} 
\paragraph{The key.} The key is the package URL. Package attributes come from a component
table keyed injectively by package URL exactly when the package URL determines name, version and
supplier;\footnote{\SB{113}{SpdxDoc.PurlFD}, \SB{120}{SpdxDoc.exists\_componentTable\_iff}.} the proof
instantiates Theorem~\ref{th:norm}. When some suppliers
are unknown (\texttt{NOASSERTION}, read as \texttt{none}) the criterion becomes a merge condition.\footnote{\RQ{110}{exists\_mergedTable\_iff}.}

\paragraph{What breaks between the formats.} Translating SPDX to CycloneDX and back is the
identity;\footnote{\SB{87}{SpdxDoc.toCdx\_toSpdx}.} in the other direction a document that comes from SPDX
lists no service,\footnote{\SB{94}{CdxDoc.isEmpty\_svc\_of\_eq\_toCdx}.} and dropping the services is not
injective.\footnote{\SB{106}{CdxDoc.toSpdx\_not\_injective}.} A conversion from CycloneDX to SPDX
therefore loses the services.

\paragraph{On real files.} We generated SPDX and CycloneDX documents with Syft for two public artefacts, then copied
them into the proofs with a short script;\footnote{\texttt{scripts/sbom\_to\_lean.py}.} the
comparisons below are proved on that data. For the Python package \texttt{requests}~2.34.2
the environment holds six packages; both formats list the same package URLs\footnote{\RD{202}{Requests.purlSet\_eq}.} and the same four dependency edges,\footnote{\RD{207}{Requests.edgeSet\_eq}.} and the dependency holds.\footnote{\RQ{82}{requestsDoc\_purlFD}.} The
nginx~1.27.3 image (arm64, pinned by digest) gives 400 dependency edges, identical in both formats.\footnote{\RD{306}{Nginx.edgeSet\_eq}, \RD{348}{Nginx.card\_edgeSet}.} SPDX lists 151 package URLs and
CycloneDX 150:\footnote{\RD{340}{Nginx.card\_spdx\_purlSet}, \RD{344}{Nginx.card\_cdx\_purlSet}.} the
extra one is the image itself, which CycloneDX keeps in its metadata without a package URL.\footnote{\RD{294}{Nginx.purlSet\_spdx\_eq}, \RD{299}{Nginx.imagePurl\_not\_mem}.} Of the other 150, 149
are Debian packages and one comes from Maven. The only discrepancy we found is in coverage:
\texttt{requests} makes its HTTPS connections through OpenSSL by way of Python's \texttt{ssl}
module, and no package of that name appears in its bill.\footnote{\RQ{92}{requestsDoc\_not\_covers\_openssl}.}
The proofs are about the documents as transcribed. They do not cover the script that reads the JSON
files, nor the Syft run that produced them.

\paragraph{What breaks between two tools.} We ran Trivy~0.77.0 on the same image, pinned by the same digest,
and copied its documents into the proofs in the same way. Trivy's two files agree: the SPDX one lists the package URLs of the CycloneDX one and that of the image, the
320 dependency edges are the same,\footnote{\TP{71}{NginxTrivy.purlSet\_spdx\_eq}, \TP{80}{NginxTrivy.edgeSet\_eq}.}
and package URL $\to$ (name, version) holds in each.\footnote{\TP{90}{NginxTrivy.cdxDoc\_purlFD}.}
Table~\ref{tab:tools} sets this bill beside Syft's.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
 & Syft & Trivy & in both\\
\midrule
package URLs & 150 & 149 & 32\\
(name, version) pairs & 150 & 149 & 149\\
dependency edges, on name and version & 400 & 320 & 320\\
\bottomrule
\end{tabular}
\caption{The nginx image seen by two tools, in their CycloneDX documents.}
\label{tab:tools}
\end{table}

As strings, only 32 package URLs are the same.\footnote{\TP{154}{ToolPair.card\_samePurl}.} Syft adds the
source package as a qualifier. For the 17 Debian packages whose version carries an epoch, it also writes the
epoch in the version, where Trivy uses a qualifier (\texttt{bsdutils@1:2.38.1-5+deb12u3} against
\texttt{bsdutils@2.38.1-5+deb12u3?epoch=1},
percent-encoded).\footnote{\TP{161}{ToolPair.syft\_bsdutils}, \TP{168}{ToolPair.trivy\_bsdutils}.}
Name and version do work as a shared key. Every pair listed by Trivy is listed by Syft, which has one more, the
Maven \texttt{libintl},\footnote{\TP{142}{ToolPair.trivyNv\_mem\_syftNv}, \TP{145}{ToolPair.syftNv\_mem\_trivyNv\_or}.}
and on that key every edge of Trivy's is one of
Syft's.\footnote{\TP{178}{ToolPair.trivyNvEdges\_mem}, \TP{184}{ToolPair.card\_syftOnly}.}

Syft has 80 more edges. Its package metadata, which the transcribed data do not hold, explain them: 74 are
Debian \texttt{Pre-Depends}, and 6 go through a virtual package (the four nginx modules on
\texttt{nginx} through \texttt{nginx-r1.27.3}, \texttt{nginx} on \texttt{sysvinit-utils}
through \texttt{lsb-base}, \texttt{base-files} on \texttt{mawk} through \texttt{awk}). Trivy also attaches its
41 top-level packages to an operating-system component that has no package URL; we counted these edges and left
them out of the table. Both tools read the same package database. They differ on what identifies a package,
and on which relations count as dependencies.

Both formats also carry statements about vulnerabilities. Appendix~\ref{app:vex} applies the same question to
them, with a real nginx advisory.

\section{From theorems to a check}
\label{sec:tool}

The check can be run without Lean, before any conversion. The script
\href{\repo/blob/\leancommit/scripts/fdcheck.py}{\texttt{fdcheck}}
of the repository needs Python's standard library alone. On an IFC model it
checks that the profile name determines the section and the material name the material
properties, that each bar is swept from its material profile, that the profiles in use have every
dimension and that the materials state a strength; on an SPDX and a CycloneDX document of the
same artefact, that the package URL determines name and version in each, and which package URLs
and dependency edges only one of them lists; on any table, a functional dependency named by its
columns. Each failure lists the offending rows and names the theorem that justifies the check,
and the exit code can stop a pipeline. On Dlubal's model of Section~\ref{sec:eurocode} it reports
the \texttt{UU} profile without two of its dimensions, used by bar~39, and the four materials
without a strength; on the two bills of \texttt{requests} every check passes. On a CSV bill with a
\texttt{formula} column, \texttt{-{}-balance} sums the atoms of each element weighted by the
stoichiometric coefficients; on the alkylation feed of the repository the balance passes and the
dependency \texttt{formula}~$\to$~\texttt{component} fails, as the theorems of
Section~\ref{sec:process} say.

\emph{A corpus.} One model and one package say little about the files engineers exchange, so
we ran the same checks on public files (Table~\ref{tab:corpus}). The script
\href{\repo/blob/\leancommit/scripts/corpus.py}{\texttt{corpus.py}}
fetches them again from the repositories, commits and image digests listed in
\texttt{data/corpus}, and reruns every check; the files themselves are not redistributed. For the
IFC models, a bar without a profile set takes the profile its geometry sweeps, through shared
representations where the exporter uses them, and its directly associated material.

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}lrrrp{6.2cm}@{}}
\hline
Source & files & with bars & bars & failed checks (files)\\
\hline
buildingSMART scenes & 35 & 10 & 118 & no profile (10), no strength (9)\\
IFC4 examples & 8 & 8 & 41 & no strength (8)\\
Other models & 7 & 7 & 486 & no profile (4), no strength (7), unnamed profile (2), profile FD (1), dimension (1)\\
SBOM pairs (Syft) & 20 & & & image only in SPDX (20)\\
\hline
\end{tabular}
\caption{The checks of \texttt{fdcheck} on public files: the certification scenes of
buildingSMART, the examples of the IFC4 specification, seven other models (Dlubal's among them),
and the SPDX and CycloneDX bills of 20 container images. ``No profile'': bars with no profile set
and no swept body; ``no strength'': materials in use without a strength property.}
\label{tab:corpus}
\end{table}

Many bars have no usable profile. They carry a profile set in the specification examples and
in four of the other models only; the certification scenes and the exports from Revit describe
them by tessellated or boundary geometry, and in 14 of the 25 files with bars some bars give no
profile to key a section table, so a translation to analysis must reconstruct sections before any check
applies.

No material in any file states a strength: 24 of the 25 files fail that check, and the other has no
material at all. The strength has to be added on the analysis side. As for the functional dependency
itself, among the bars that do give a profile it fails in a single file, a sample house where the name \texttt{30mm\_Square} denotes a rectangle on
13 bars and an arbitrary outline on 5; normalising that file into a profile table would have to
choose between them; at least 5 of the 18 bars would have to be corrected.\footnote{\EX{64}{defect\_thirteen\_five}.} The 20 pairs of bills, from \texttt{alpine} to \texttt{traefik} and from 1 to
349 components, all behave as the \texttt{nginx} pair of Section~\ref{sec:data}: both functional
dependencies hold, the dependency edges agree, and the image itself is the one package URL listed
only in SPDX.

The proofs say what a result of the check means. When it passes, the tables can be built, and checks such
as the Eurocode cross-section resistance give the same verdict on both sides. When it fails, no table with
that key is correct. They say nothing about the script, which could have a bug, as could the parsers that
read the files. We have tests for it and no proof. The encodings are a further limit: those of IFC, SPDX and
CycloneDX cover a few attributes each, chosen by hand, and nothing proves that they match the standards.

\section{Discussion and limitations}
\label{sec:discussion}

The mathematics is elementary. The question about keys is Theorem~\ref{th:norm} in all three fields; the
rest is arithmetic, finite case analysis, a derivative and some linear algebra. The
theorem is the universal property of a quotient: a map factors through another exactly
when it is constant on its fibres. Formalising it forced us to write down each assumption of an
encoding: services dropped by SPDX, cladding with no analytical bar, a
translation of VEX states that neither standard fixes, isomers merged under one formula. A reader can
dispute any of them, and check it again when a standard changes.

\emph{Related work.} The question was raised for lifecycle bills of materials by Paviot,
Fortineau and Lamouri~\cite{paviot2026}. Functorial data migration~\cite{spivak2012} and algebraic data
integration~\cite{schultz2017} give a categorical account of schema translation in general. On
the engineering side, rule checking of building models~\cite{eastman2009,solihin2015} and its
recent automation~\cite{goh2024} test a model against a code; the check here concerns the
conversion between two models, before any code applies.

\emph{Other formalisations.} Armstrong, Nakamura and Rudnicki~\cite{mizar2002} formalised the whole of
Armstrong's 1974 paper in Mizar in 2002. In Coq, Malecha et al.~\cite{malecha2010} verified a small
database system, and Benzaken, Contejean and Dumbrava~\cite{benzaken2014} formalised the relational
model with its queries, proved Armstrong's rules sound and complete, and proved sound the chase, a
procedure that infers more general dependencies; Dumbrava's thesis~\cite{dumbrava2016} adds
the rules for multivalued dependencies and proves them sound, with completeness for functional
dependencies only. These libraries go much further than ours on queries.
Our proof of Armstrong's theorem follows the same idea as theirs, a table of two rows that agree
exactly on $X^+$; it does not assume that the columns are finite in number, which the Coq proof does.
In Lean, the repository lithoglyph~\cite{lithoglyph} proves Heath's theorem for tables whose columns
are named by character strings, and defines the normal forms. We found no formalisation, in any of
these systems, of the decomposition into Boyce--Codd normal form with its proof, nor of the
completeness theorem of Beeri, Fagin and Howard, but our search was not exhaustive. None of the works above applies the theory to engineering
data.

\emph{Cost.} Writing the proofs requires familiarity with Lean and Mathlib. The proofs of the
applications are short, because they reuse one theorem.

\emph{Future work.} The declaration of performance of construction products (Regulation (EU)
No~305/2011, Annex~III~\cite{cpr2011}) plays the role for components that a component proof plays
for software, and the portal frame calls for the member checks that are missing (buckling,
bending, combined actions). Gibson~\cite{gibson2026} models multi-view consistency in systems
engineering by a sheaf condition verified in Lean, and bond graphs have been formalised in HOL
Light~\cite{qasim2022} and in lean-pool~\cite{leanpool}; both are natural places to ask the same
transfer question. An energy balance for the refinery stream of Section~\ref{sec:process} would
need enthalpies and chemical potentials, which are not formalised here.

\section{Conclusion}

Before converting a bill of materials, check that its key determines the attributes to be moved. In the
files we tried, this condition was seldom the obstacle: it failed in one IFC file out of 25. The data were
more often missing, with no strength on any material and no profile on some bars in 14 files, or the key was
written differently by two tools, as with the package URL. A converter should therefore report three things:
the keys that carry two values, the attributes that are absent, and the lines that it drops.

\paragraph{Code availability.} The Lean sources, the \texttt{fdcheck} script and its tests are at
\url{https://github.com/Commutator-IO/FunctionalDependency}, under the Apache~2.0 licence; the general
theory is in lean-pool, project \texttt{RelationalDependencies}~\cite{leanpoolrd}, under the same licence.

\paragraph{Declaration of generative AI use.} During the preparation of this work the author used
Claude (Anthropic) to write the Lean code and to draft most of the text. After using this tool, the
author reviewed and edited the content as needed, checked every proof with the Lean kernel, and
takes full responsibility for the content of the publication.

\appendix

\section{Going further: the theory of dependencies}
\label{app:theory}

The check of Section~\ref{sec:fd} handles one dependency at a time. This appendix gives the classical
results for several: the exact condition for a split, the rules that derive dependencies from others, and
the algorithms. Everything is proved in Lean: the general results in lean-pool, project
\texttt{RelationalDependencies}~\cite{leanpoolrd}, the rest in the repository.

\subsection{The exact condition for a split}

The dependency in Heath's theorem (Theorem~\ref{th:heath}) is sufficient but not
necessary: the full table on $\{\ast\}\times\{0,1\}\times\{0,1\}$ is the join of its projections,
although $A$ does not determine $B$.\footnote{\BA{166}{join\_proj\_univ},
\BA{173}{not\_fd\_univ}.} The exact condition was found by Fagin~\cite{fagin1977}. The
\emph{multivalued dependency} $A\twoheadrightarrow B$ holds in $T$ when, for any two rows
$(a,b,c)$ and $(a,b',c')$ with the same value of $A$, the row $(a,b,c')$ is also in $T$: the
values of $B$ and of $C$ that go with a given $a$ combine freely.\footnote{\BA{178}{MVD}.}

\begin{theorem}[Fagin~\cite{fagin1977}]\label{th:fagin}
$T$ is the join of its projections on $A,B$ and on $A,C$ if and only if
$A\twoheadrightarrow B$ holds in $T$.\footnote{\BA{188}{join\_proj\_eq\_iff\_mvd}.}
\end{theorem}

\begin{proof}
If $T$ is the join, the rows $(a,b,c)$ and $(a,b',c')$ give the pairs $(a,b)$ and $(a,c')$, so
$(a,b,c')$ is in the join, hence in $T$. Conversely, a triple $(a,b,c)$ of the join comes from rows
$(a,b,c')$ and $(a,b',c)$, and the multivalued dependency applied to these two rows gives
$(a,b,c)$.
\end{proof}

A functional dependency is a multivalued one,\footnote{\BA{181}{mvd\_of\_fd}.} so Heath's
theorem is the special case; the full table above satisfies $A\twoheadrightarrow B$ without
$A\to B$.\footnote{\BA{199}{mvd\_univ}.} The three bills use the functional dependency,
because in each of them it is what the data must satisfy anyway.

\subsection{Several dependencies at once: Armstrong's rules}

A schema usually carries several dependencies, and one wants to know which others follow from
them. In the steel example the grade determines the yield strength and the profile determines
the area; does the pair (profile, grade) determine the pair (area, yield strength)? Armstrong
answered such questions with three rules~\cite{armstrong1974}. For sets of columns $X,Y,Z$:
\begin{itemize}
\item \emph{reflexivity}: $X\to Y$ whenever $Y\subseteq X$;
\item \emph{augmentation}: from $X\to Y$, infer $X\cup Z\to Y\cup Z$;
\item \emph{transitivity}: from $X\to Y$ and $Y\to Z$, infer $X\to Z$.
\end{itemize}
Here a table is a set of rows, a row gives a value to every column, and $X\to Y$ holds when two
rows that agree on all columns of $X$ agree on all columns of $Y$.\footnote{\AR{69}{Sat},
\AR{91}{Derives}.}

\begin{theorem}[Armstrong~\cite{armstrong1974}]\label{th:armstrong}
Let $F$ be a set of functional dependencies. A dependency $X\to Y$ can be derived from $F$ by
the three rules if and only if it holds in every table that satisfies all of
$F$.\footnote{\AR{176}{derives\_iff\_sat}.}
\end{theorem}

\begin{proof}
The rules are sound: each preserves satisfaction in a given table, so by induction on the
derivation every derived dependency holds wherever $F$ holds.\footnote{\AR{100}{sat\_of\_derives}.}
For completeness, call the \emph{closure} $X^+$ the set of columns $a$ such that $X\to\{a\}$ can be
derived; a derivation of $X\to Y$ exists exactly when $Y\subseteq X^+$, using the union rule, itself
derived from the three.\footnote{\AR{109}{Derives.union}, \AR{137}{derives\_iff\_subset\_closure}.}
Now take the table with two rows that agree exactly on the columns of $X^+$. A dependency
$W\to Z$ of $F$ holds in it: if the rows agree on $W$, then $W\subseteq X^+$, so $X\to W$ and then
$X\to Z$ are derived, and $Z\subseteq X^+$. If $X\to Y$ holds in every table satisfying $F$, it holds
in this one; the rows agree on $X\subseteq X^+$, hence on $Y$, so $Y\subseteq X^+$ and $X\to Y$ is
derived.\footnote{\AR{148}{derives\_of\_sat}.}
\end{proof}

In the steel example, reflexivity gives (profile, grade) $\to$ profile, transitivity with
profile $\to$ area gives (profile, grade) $\to$ area, likewise for the yield strength, and the
union rule combines the two.\footnote{The \texttt{example} at the end of the Armstrong file.} A
check on a cross-section, which reads the area and the yield strength, therefore depends only on
the profile and the grade. The closure $X^+$ is also what databases compute to find the keys of a
table: $X$ is a key when $X^+$ contains every column.

\subsection{Both kinds of dependency together}

Armstrong's rules handle functional dependencies. A schema may also carry multivalued ones, which
Fagin's theorem makes the exact condition for a split in two, and the two kinds interact. Let the
table have a finite set of columns, and write $\overline{Y}$ for the columns outside $Y$. The
dependency $X\twoheadrightarrow Y$ holds when, for any two rows that agree on $X$, the table contains
the row equal to the first on $Y$ and to the second on $\overline{Y}$. As before, this says that the
table is recovered from its projections on $X\cup Y$ and on
$X\cup\overline{Y}$.\footnote{\MV{56}{SatMulti}, \MV{61}{satMulti\_iff\_lossless}.} Beeri, Fagin and
Howard~\cite{beeri1977} gave the rules to add to Armstrong's three:
\begin{itemize}
\item \emph{complement}: from $X\twoheadrightarrow Y$, infer $X\twoheadrightarrow\overline{Y}$;
\item \emph{augmentation}: from $X\twoheadrightarrow Y$ and $Z\subseteq W$, infer
  $X\cup W\twoheadrightarrow Y\cup Z$;
\item \emph{transitivity}: from $X\twoheadrightarrow Y$ and $Y\twoheadrightarrow Z$, infer
  $X\twoheadrightarrow Z\setminus Y$;
\item \emph{from functional to multivalued}: from $X\to Y$, infer $X\twoheadrightarrow Y$;
\item \emph{from multivalued to functional}: from $X\twoheadrightarrow Z$ and $Y\to W$, with
  $W\subseteq Z$ and $Y\cap Z=\emptyset$, infer $X\to W$.
\end{itemize}

\begin{theorem}[Beeri, Fagin and Howard~\cite{beeri1977}]\label{th:bfh}
Let $D$ be a set of functional and multivalued dependencies over finitely many columns. A dependency
of either kind can be derived from $D$ by these eight rules if and only if it holds in every table
that satisfies all of $D$.\footnote{\MV{105}{Entails}, \MV{418}{entails\_iff\_satisfies}.}
\end{theorem}

\begin{proof}
Each rule preserves satisfaction in a given table, so the rules are
sound.\footnote{\MV{192}{satisfies\_of\_entails}.} For completeness, fix $X$. The sets $Y$ for which
$X\twoheadrightarrow Y$ can be derived are closed under complement, union and intersection. Put two
columns in the same block when no such $Y$ contains one without the other. The columns are finite in
number, so each block $B$ is itself such a set: $X\twoheadrightarrow B$ can be
derived.\footnote{\MV{293}{entails\_basisBlock}.} A column of the closure $X^+$ is alone in its block.

Take the table of all rows with entries true or false that are true on $X^+$ and constant on each
block.\footnote{\MV{320}{model}.} It satisfies $D$. For $W\to Z$ in $D$, let two rows agree on $W$ and
let $a$ be a column of $Z$, with block $B$. If $B$ meets $W$, the rows agree at a column of $B$, hence
at $a$. If not, $X\twoheadrightarrow B$ and $W\to\{a\}$ give $X\to\{a\}$ by the last rule, and both rows
are true at $a$. For $W\twoheadrightarrow Z$ in $D$, the row made of the first on $Z$ and the second
elsewhere is true on $X^+$; it is constant on a block $B$ that meets $W$, since the two rows agree on
all of $B$, and on a block that does not, since the rules then give $X\twoheadrightarrow Z\cap B$, so
that $Z$ contains all of $B$ or none of it.

Now suppose $X\to Y$ holds in this table. The row true everywhere and the row true exactly on $X^+$
agree on $X$, hence on $Y$, so $Y\subseteq X^+$ and $X\to Y$ can be derived. Suppose instead that
$X\twoheadrightarrow Y$ holds, and let $a$ be a column of $Y$ with block $B$. If $a$ is in $X^+$, then
$B=\{a\}\subseteq Y$. Otherwise the row true everywhere and the row false exactly on $B$ agree on $X$;
the row equal to the first on $Y$ and to the second elsewhere is in the table and true at $a$, so it is
true on all of $B$, which forces $B\subseteq Y$. Thus $Y$ is a union of blocks, and
$X\twoheadrightarrow Y$ can be derived.\footnote{\MV{411}{entails\_of\_satisfies}.}
\end{proof}

When $D$ contains only functional dependencies, the additional rules give no new functional
one: Armstrong's three already derive them
all.\footnote{\MV{424}{entails\_functional\_iff\_derives}.} This is the case of the three bills,
which do not use Theorem~\ref{th:bfh}.

\subsection{Computing, splitting, repairing, updating}

\emph{Computing a closure.} The closure $X^+$ is found by an algorithm~\cite{beeri1979}: start from
$X$, and as long as some dependency $W\to Z$ of $F$ has $W$ inside the current set but not $Z$, add
$Z$. Each dependency is used at most once, so the algorithm stops, and it returns exactly
$X^+$.\footnote{\CL{43}{attrClosure}, \CL{129}{mem\_attrClosure\_iff}.} Whether a dependency follows from
others, and whether a set of columns is enough to identify a row, can then be decided by
computation.\footnote{\CL{123}{derives\_iff\_subset\_attrClosure}, \CL{140}{isSuperkey\_iff}.} With
profile $\to$ area and grade $\to$ yield strength, the closure of (profile, grade) contains the area
and the yield strength, and that of the profile alone does not contain the yield strength.

\emph{Splitting a table completely.} A set of columns $S$ is in \emph{Boyce--Codd normal form} when
any $X\subseteq S$ that determines a column of $S$ outside $X$ determines all of $S$. If some $X$
violates this, split $S$ into the columns that $X$ determines, and $X$ together with the others;
then start again on each part.

\begin{theorem}\label{th:bcnf}
This procedure stops. Every part it returns is in Boyce--Codd normal form, every column is in some
part, and the parts lose nothing: in any table that satisfies $F$, if a row agrees on each part
with some row of the table, it agrees on all of $S$ with a single row of the
table.\footnote{\BC{74}{decompose}, \BC{100}{bcnf\_of\_mem\_decompose}, \BC{120}{exists\_mem\_decompose},
\BC{156}{lossless\_decompose}.}
\end{theorem}

\begin{proof}
Both parts have fewer columns than $S$: the first because $X$ does not determine all of $S$, the
second because it leaves out a column that $X$ determines. The procedure therefore stops, and it
stops only on parts without a violation. For the last claim, reason by induction. A row $t$ agrees
with a row $u$ on the first part and with a row $v$ on the second. Both parts contain $X$, so $u$ and
$v$ agree on $X$, hence on everything $X$ determines; $v$ then agrees with $t$ on the first part too.
\end{proof}

The procedure is proved correct but cannot be run as it stands: it assumes that a violation is
chosen whenever one exists, and does not say how to find it. Lean does decide whether a given set of
columns is in normal form, by computing the closure of each of its subsets, which takes exponential
time. Section~\ref{app:steel} follows the procedure by hand on a table of six columns, with
every step checked this way.

The theorem says nothing about the dependencies of $F$ that straddle two parts: checking them may
require joining the parts again, a known limit of this normal form.

\emph{Repairing a table.} When $X\to Y$ fails, its \emph{defect} is the least number of rows to remove
so that it holds on the others~\cite{kivinen1995}. The best choice keeps, for each value of $X$, the
rows that carry its most frequent value of $Y$, and the defect is zero exactly when the dependency
holds.\footnote{\AP{91}{defect\_isLeast}, \AP{103}{defect\_eq\_zero\_iff}.} The defect measures how far a
file is from being convertible, while the check only answers yes or no.

\emph{Updating.} In the separate table, changing the value attached to a key changes it for every row
that refers to that key, and the dependency still holds. In the flat table, changing the value on one
row breaks the dependency as soon as another row has the same
key.\footnote{\UP{27}{holds\_update\_entry}, \UP{39}{not\_holds\_update\_row}.}

\subsection{Example: why an analysis model has three tables}
\label{app:steel}

The theory also gives back the layout of the
analysis model. Write the members as one flat table with six columns: bar, profile, grade, $A$,
$f_y$, $E$. Three dependencies hold: bar $\to$ (profile, grade), profile $\to A$ and grade
$\to (f_y,E)$. The closure of the bar contains all six columns, so the bar identifies a
row.\footnote{\FT{76}{bar\_isSuperkey}.} The table is not in Boyce--Codd normal form, because the profile
determines the area and nothing else. Splitting along it gives a first table (profile, $A$) and
leaves (bar, profile, grade, $f_y$, $E$), in which the grade is again at fault; splitting along the
grade gives (grade, $f_y$, $E$) and (bar, profile,
grade).\footnote{\FT{80}{violates\_profile}, \FT{94}{split\_profile}, \FT{84}{violates\_grade},
\FT{102}{split\_grade}.} These three tables are in normal
form:\footnote{\FT{87}{bcnf\_sections}, \FT{89}{bcnf\_materials}, \FT{91}{bcnf\_bars}.} they are the
sections, the materials and the bars of Figure~\ref{fig:bim}. A building model in which the two
dependencies hold therefore loses nothing when it is stored in
them.\footnote{\FT{139}{BimModel.sat\_steelDeps\_iff}, \FT{155}{BimModel.lossless\_tables}.}

The layout also matters when a value is corrected. If the yield strength of S355 was mistyped,
changing it in the material table corrects every bar and keeps the dependency. Changing it on one
beam of the building model, while another keeps the old value, breaks the dependency, and the
material table can no longer be
built.\footnote{\FT{168}{AnalyticalModel.gradeFD\_flatten\_setFy}, \FT{177}{BimModel.not\_gradeFD\_setFy}.}

\subsection{The same question for mathematicians and for databases}

Nothing above uses more than sets and functions, so the question can be put in either vocabulary.

\emph{Sets.} A column $Y$ is a function of a column $X$ exactly when $Y$ is constant on each fibre
$X^{-1}(x)$; it then factors through the image of $X$, and the separate table of
Theorem~\ref{th:norm} is that image. This is the universal property of the quotient of $R$ by the
equivalence relation ``same value of $X$''.

\emph{Relational databases.} Theorem~\ref{th:heath} is the reason behind the normal forms of
database design~\cite{codd1970}: in Boyce--Codd normal form every functional dependency that is
not trivial has a key on its left (third normal form relaxes this slightly), so that each fact is
stored once and an update cannot make two copies disagree. Theorem~\ref{th:bcnf} reaches this form by
repeated splitting.

\subsection{Merging species in a linear reaction system}
\label{app:linear}

Section~\ref{sec:process} merges species into groups. For a linear system $c' = Ac$ and a linear lumping $L$ onto the groups, this is the theorem of
Wei and Kuo: an exact lumped system $\hat c' = B\hat c$ with $BL = LA$ exists if and only if the
kernel of $L$ is stable by $A$, and $B$ is then unique.\footnote{\AK{297}{exists\_linear\_lumped\_iff}, \AK{316}{linear\_lumped\_unique}.}
The proof takes a linear right inverse $g$ of $L$ and sets $B = LAg$; stability of the kernel is
what makes $BL = LA$ hold on every state, and the surjectivity of $L$ makes $B$ unique. Stability of the kernel is the functional
dependency of the groups' velocity on the groups, read linearly: it compares the velocities of
two states whose difference has no group component.

\section{Vulnerability statements about a software bill}
\label{app:vex}

Software bills also carry statements about vulnerabilities. The same question applies to them: what has to
be recorded for a statement to follow from the bill, and what does a translation between formats lose?

\paragraph{Component proofs and VEX.} A vulnerability exploitability exchange (VEX) statement
says whether a known vulnerability affects a component. A machine-checked proof about a component
can justify a \emph{not affected} statement only if it applies to the artefact listed. The 2026
Lean proof about the TLS~1.3 client of OpenSSL~\cite{axiom2026} holds for a WebAssembly build in
one configuration. Name and version then do not decide whether it applies, since a WebAssembly
and a native build share both;\footnote{\VX{93}{not\_exists\_decider\_nameVersion}.} recording target and
configuration does.\footnote{\VX{103}{exists\_decider\_full}.} The OpenSSL of the nginx image, a native
Debian build, is outside the proof.\footnote{\RQ{102}{nginx\_openssl\_not\_wasm}.} A statement citing a sound
proof that applies and covers the fault is true,\footnote{\VX{133}{VexStatement.not\_affected\_of\_admissible}.}
and a functional-correctness proof does not justify a statement about a timing side channel.\footnote{\VX{146}{not\_admissible\_timing}.}

\paragraph{A real advisory.} In November 2026 a group of nginx flaws was disclosed as
NGINX2Root~\cite{xint2026}. For the main one, CVE-2026-123007 (memory corruption in HTTP/2 flow
control), the nginx advisories list releases 1.9.5 to 1.31.8 as vulnerable and 1.30.7 and 1.31.9
onwards as fixed~\cite{nginxadv}; the disclosure adds that HTTP/2 must be enabled and that
distribution packages may carry a backported fix. The release of our nginx image, 1.27.3, is in
the range.\footnote{\NR{76}{vulnerable\_1\_27\_3}.} What the bill records still does not decide whether a
deployment is exposed: not the version alone, since HTTP/2 may be off,\footnote{\NR{85}{not\_exists\_decider\_version}.} nor version and HTTP/2 together, since the fix may be
backported;\footnote{\NR{93}{not\_exists\_decider\_version\_http2}.} the three together do.\footnote{\NR{102}{exists\_decider\_full}.} A \emph{not affected} statement can rest on the bill alone only
for a release outside the range.\footnote{\NR{110}{not\_exposed\_of\_not\_vulnerable}.} The model encodes the
advisory's precondition, not the code of nginx.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=stealth,
  st/.style={draw,rounded corners,minimum width=4.2cm,inner sep=3pt},
  sp/.style={draw,rounded corners,minimum width=3.2cm,inner sep=3pt,fill=black!3}]
\node[font=\bfseries] at (0,0.9) {CycloneDX 1.7 state};
\node[font=\bfseries] at (8,0.9) {SPDX 3.0.1 status};
\node[st] (r)  at (0,0)    {\texttt{resolved}};
\node[st] (rp) at (0,-0.8) {\texttt{resolved\_with\_pedigree}};
\node[st] (ex) at (0,-2.0) {\texttt{exploitable}};
\node[st] (it) at (0,-3.0) {\texttt{in\_triage}};
\node[st] (na) at (0,-4.2) {\texttt{not\_affected}};
\node[st,dashed,text=black!50] (fp) at (0,-5.2) {\texttt{false\_positive}};
\node[sp] (fx) at (8,-0.4) {fixed};
\node[sp] (af) at (8,-2.0) {affected};
\node[sp] (ui) at (8,-3.0) {under investigation};
\node[sp] (nn) at (8,-4.2) {not affected};
\draw[->] (r) -- (fx); \draw[->] (rp) -- (fx);
\draw[->] (ex) -- node[above=1pt,font=\footnotesize]{if a recommendation is given} (af);
\draw[->] (it) -- (ui);
\draw[->] (na) -- node[above=1pt,font=\footnotesize]{if a justification or detail is given} (nn);
\node[black!55,anchor=west,font=\footnotesize] at (2.3,-5.2) {no image};
\end{tikzpicture}
\caption{The translation of VEX states used here. Two states merge, one has
no image, and two arrows carry a condition: together these decide when the translation loses
nothing.}
\label{fig:vex}
\end{figure}

Both formats carry VEX statements, with different vocabularies: six analysis states and nine
justifications in CycloneDX~1.7, four statuses and five justification types in the Security
profile of SPDX~3.0.1, where a \emph{not affected} statement needs a justification or an impact
statement and an \emph{affected} statement needs an action statement. With the translation of
states of Figure~\ref{fig:vex}, a CycloneDX analysis translates to a valid SPDX statement exactly
when its state is not \texttt{false\_positive}, a \texttt{not\_affected} state comes with a
justification or a detail, and an \texttt{exploitable} state comes with a recommendation, whatever
the translation of justifications.\footnote{\VB{127}{translate\_valid\_iff}.} The translation forgets the
pedigree of a resolution,\footnote{\VB{133}{statusOf\_not\_injective}.} every translation of the nine
justifications into the five identifies two of them,\footnote{\VB{158}{not\_injective\_justification}.} and
in the other direction the four SPDX statuses come back without loss.\footnote{\VB{172}{statusOf\_fromSpdx}.} The translation of states is a choice of this article;
neither specification fixes one.

\end{document}